\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in,headheight=14pt]{geometry}
\usepackage{fancyhdr}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,microtype,enumitem}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{263E3A}
\definecolor{wine}{HTML}{713444}
\usepackage[colorlinks=true,linkcolor=wine,citecolor=ink,urlcolor=ink,pdftitle={Two Doors to Silence},pdfauthor={Nathan Strech}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\AtBeginDocument{\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\half}{\tfrac12}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\eps}{\varepsilon}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist{itemsep=2pt,topsep=3pt}
\title{\vspace{-1.6cm}\color{ink}\textbf{Two Doors to Silence}\\[4pt]\large Accumulating reflection zeros for slow waves and for nearly extremal black holes}
\author{Nathan Strech\\[2pt]\small ORCID \href{https://orcid.org/0009-0002-9371-1815}{0009-0002-9371-1815}\quad\textperiodcentered\quad \href{https://nstre.ch/map}{nstre.ch/map}}
\date{\small 1 January 2027}
\begin{document}
\maketitle
\begin{abstract}
\noindent
A partial wave scattered by a black hole is called silent if its reflected amplitude vanishes at a real frequency. We ask when silent waves of a charged massive scalar field accumulate as $\kappa=\eps p$ tends to zero, where $\eps$ is the half-gap between the horizons and $p$ the momentum at infinity, in units of the hole's mass. We study two regimes. On a fixed Kerr--Newman hole with charge $Q\ne0$, silent waves of arbitrarily small speed exist, for field charges chosen wave by wave, if and only if $\mu\sqrt{1-Q^2}>\ell+\frac12$. On nonrotating holes with $Q\to1^-$, one field of fixed positive mass and positive charge has silent waves with bounded thermal detuning if and only if $q^2-\mu^2>(\ell+\frac12)^2$. In both cases there are sequences with asymptotically constant ratio. Both thresholds follow from one estimate, $\liminf J\ln^2(1/\kappa)\ge\pi^2$, for an effective constant $J$ of the radial equation. We show sharpness by constructing exact zeros with $J\ln^2(1/\kappa)\to\pi^2$ when the field charge and hole vary together. One zero of the second kind is certified with interval arithmetic.
\end{abstract}

\paragraph{Research method and review status.}
Nathan Strech directed the investigation and passed results between OpenAI's ChatGPT and Anthropic's Claude, asking each to challenge the other and reproduce calculations. ChatGPT supplied the bounded-detuning slow criterion, the trace argument, the lower bound and the interval certificate. Claude proposed the common criterion and fixed-field theorem, removed the slow detuning assumption, simplified the lower-bound proof and wrote the initial manuscript. OpenAI's Codex (GPT-6) revised the proofs, developed the critical-scale argument in Sections~\ref{sec:uniform} and~\ref{sec:border}, and checked the numerical examples with a separate solver. Claude rederived that argument, extended it to all masses and angular indices (Remark~\ref{rem:general}) and tested it numerically. The systems shared formulas and inputs. Full human verification and external peer review remain outstanding.

\section{Introduction}
Zero reflection is two real conditions on a wave. For a given hole and a given field there is in general no reason why they should be met at any frequency. The companion paper \cite{T} gives a necessary condition for a single silent wave. Three exponents, mapped by $a\mapsto\arccos(\e^{-\pi a})$, must give the angles of a spherical triangle. It also constructs silent solutions of the radial equation when two of its parameters are free. Here we ask which \emph{physical} families contain infinitely many silent waves.

We look for accumulation where the radial equation degenerates, in the limit $\kappa=\eps p\to0$. We focus on two cases. Either the wave is slow, $p\to0$ on a fixed hole, or the hole is nearly extremal and therefore cold, $\eps\to0$ at a momentum bounded away from zero. We call them the slow and the cold door.

Units are $G=c=\hbar=k_B=1$, and the hole has mass $M=1$. So $\mu$ and $q$ stand for $M\mu$ and $Mq$, and $Q$ for $Q/M$. The speed of a wave is $p/\omega$.

\begin{theorem}[Slow door]\label{thm:slow}
Fix a Kerr--Newman hole with two distinct horizons and $Q\ne0$, a field mass $\mu>0$ and angular indices $\ell,m$. Let the field charge be chosen separately for each wave. Silent waves with speeds tending to zero exist if and only if
\begin{equation}\label{slowcond}
 \mu\sqrt{1-Q^2}>\ell+\half .
\end{equation}
Along every such sequence $qQ\to\mu$. There is one with $p_{n+1}/p_n\to\e^{-\pi/\nu}$, $\nu^2=\mu^2(1-Q^2)-(\ell+\half)^2$. A field with one fixed charge has no silent waves of arbitrarily small speed on a fixed hole.
\end{theorem}

\begin{theorem}[Cold door, one fixed field]\label{thm:cold}
Fix a field with mass $\mu>0$ and charge $q>0$, and an angular index $\ell$. Consider nonrotating holes with $Q=\sqrt{1-\eps^2}$. Silent waves with $\eps\to0$ and bounded $(\omega-q\Phi_H)/T_H$ exist if and only if
\begin{equation}\label{coldcond}
 q^2-\mu^2>(\ell+\half)^2 .
\end{equation}
Then $\omega\to q$, and there is a sequence with $\eps_{n+1}/\eps_n\to\e^{-\pi/\nu}$, $\nu^2=q^2-\mu^2-(\ell+\half)^2$.
\end{theorem}

In Theorem~\ref{thm:cold} nothing about the field is adjusted. The hole and the frequency vary. It is a statement about a family of stationary backgrounds. It does not describe one hole that evolves, since an evolving hole has no reason to stop at the values $\eps_n$.

\paragraph{One lock.} Write $N=\ln(1/\kappa)$. Under boundedness assumptions the radial constant $J$ satisfies $\liminf JN^2\ge\pi^2$ along silent waves (Theorem~\ref{thm:lock}). In the two families $J=J_*+O(\kappa)$, so $J_*>0$ is necessary. With this strict inequality, varying one parameter besides $\kappa$ gives the modulus crossing needed to produce zeros by winding (Theorem~\ref{thm:ladder}). For the slow case we first bound the detuning (Lemma~\ref{lem:beta}). Section~\ref{sec:border} shows why a limit $J_*=0$ without a rate is different.

\paragraph{Scope.} We treat linear spin-zero test fields, one partial wave at a time, with $\omega>\mu$. Silent waves that do not belong to one of the two limits are not excluded. In the cold case the bound on $(\omega-q\Phi_H)/T_H$ is an assumption.

\section{Setting and facts from the companion paper}\label{sec:set}
\subsection{The equation}
Let $j$ be the spin parameter, $\eps=\sqrt{1-j^2-Q^2}>0$, $r_\pm=1\pm\eps$ and $r=1+\eps z$. For a field of mass $\mu$, charge $q$, frequency $\omega>\mu$ and momentum $p=\sqrt{\omega^2-\mu^2}$ the separated radial equation is
\begin{equation}\label{rad}
 (DR')'+\left[\frac{(Lz+S)^2}{D}+\kappa^2D+2\kappa\eta z+C\right]R=0,\qquad D=z^2-1,\quad z>1,\quad \kappa=\eps p,
\end{equation}
\begin{equation}\label{dict}
 L=2\omega-qQ,\quad S=\frac{L-Q^2\omega-jm}{\eps},\quad \eta=\frac{\omega L-\mu^2}{p},\quad C=2\eps\omega S-(1+\eps^2)\mu^2-\lambda .
\end{equation}
Here $\lambda=\Lambda_{\ell m}+j^2\omega^2-2jm\omega$, and $\Lambda_{\ell m}$ is the eigenvalue of $-\nabla^2_{S^2}-j^2p^2\cos^2\theta$ that tends to $\ell(\ell+1)$. It satisfies
\begin{equation}\label{Lam}
 \ell(\ell+1)-j^2p^2\le\Lambda_{\ell m}\le\ell(\ell+1),\qquad \lambda\ge(j\omega-m)^2-j^2p^2 .
\end{equation}
Put $h=L+S$, $f=L-\eta$, $d=S-\eta$ and
\begin{equation}\label{J}
 J=C+L^2-\tfrac14 .
\end{equation}
With $A_+=r_+^2+j^2$ one has $\eps h=A_+\omega-jm-qQr_+$, and
\begin{equation}\label{price}
 2\pi h=\frac{\omega-m\Omega_H-q\Phi_H}{T_H},\qquad \Omega_H=\frac j{A_+},\quad \Phi_H=\frac{Qr_+}{A_+},\quad T_H=\frac{\eps}{2\pi A_+} .
\end{equation}

A solution $R\ne0$ is \emph{silent} if $(z-1)^{\ii h/2}R$ is analytic at $z=1$ and $R=A_{\rm in}\e^{-\ii\kappa z}z^{-1-\ii\eta}(1+O(1/z))$ with $A_{\rm in}\neq0$ as $z\to+\infty$. With time dependence $\e^{-\ii\omega t}$ this is a wave that is purely ingoing at the horizon and has no outgoing part at infinity.

\subsection{Four facts}\label{sec:facts}
We use the following results of \cite{T}. Write $H=\e^{-2\pi L}$, $B=\e^{-2\pi S}$, $A=\e^{-2\pi\eta}$.

\medskip\noindent\textbf{(F1) Triangle condition} \cite[Thm.~1.1, Cor.~6.2]{T}. For a silent wave $h,f,d>0$ and $2\pi h>2\ln(1+2\e^{2\pi\eta})$.

\medskip\noindent\textbf{(F2) Energy identity} \cite[(3.11), Prop.~3.4]{T}. For a silent wave put $Y(s)=R(1-\ii s)$, $s>0$. Then $|Y(s)|\to|A_0|>0$ as $s\downarrow0$, $Y$ decays exponentially, and
\begin{equation}\label{energy}
 (J+2\kappa\eta)\int_0^\infty|Y|^2\dd s=h|A_0|^2+\int_0^\infty\Bigl(\bigl|sY'+\half Y\bigr|^2+\Bigl[\kappa^2s^2+\frac{(L-S)^2}{4+s^2}\Bigr]|Y|^2\Bigr)\dd s .
\end{equation}
Moreover $J>\kappa\max(h,f,d)>0$.

\medskip\noindent\textbf{(F3) Horizon series} \cite[Sect.~4, Step~2]{T}. Let $F$ be $R$ without its exponential and its powers at $z=\pm1$, with $F=1$ at $z=1$. Its Taylor coefficients at $z=1$ are bounded by $K(3/4)^n$, uniformly for $(L,S,\eta,C)$ in a compact set and $0<\kappa\le\frac14$.

\medskip\noindent\textbf{(F4) Matching} \cite[Sect.~4]{T}. For $\nu>0$ let
\begin{equation}\label{rho}
 \rho(L,S,\eta,\nu)=\frac{I_+O_-}{I_-O_+},\quad
 I_\pm=\frac{2^{1/2-\ii S\mp\ii\nu}\Gamma(1-\ii h)\Gamma(\pm2\ii\nu)}{\Gamma(\half-\ii S\pm\ii\nu)\Gamma(\half-\ii L\pm\ii\nu)},\quad
 O_\pm=\frac{(2\ii)^{1/2\pm\ii\nu}\Gamma(\mp2\ii\nu)}{\Gamma(\half+\ii\eta\mp\ii\nu)} .
\end{equation}
For $J=\nu^2$, silence is equivalent to $\mathcal D=0$ for the continuous normalized determinant defined below. For parameters in compact subsets of $\mathbb R^3\times(0,\infty)$ in $(L,S,\eta,\nu)$ it satisfies
\begin{equation}\label{match}
 \mathcal D=\rho(L,S,\eta,\nu)-\kappa^{2\ii\nu}+O(\sqrt\kappa) .
\end{equation}
The modulus of $\rho$ obeys, with $t=\e^{2\pi\nu}$,
\begin{equation}\label{mod}
 |\rho|^2-1=-\frac{(t^2-1)\,t\;\Sigma}{(t+H)(t+B)(1+At)},\qquad \Sigma=A(1-HB)-H-B-2HB\cosh2\pi\nu .
\end{equation}

\subsection{Uniform matching, including small exponents}\label{sec:uniform}
Here we justify the uniformity in (F4) and extend it to the scale used in Section~\ref{sec:border}. For bounded real $L,S,\eta$, $C=\tfrac14+\nu^2-L^2$ and fixed $0<c_1<c_2$, we claim
\begin{equation}\label{critical}
 c_1\le \nu N\le c_2
 \quad\Longrightarrow\quad
 \mathcal D=\rho-\kappa^{2\ii\nu}+O(N^2\sqrt\kappa)
           =\rho-\kappa^{2\ii\nu}+o(\nu).
\end{equation}
In particular we need control as the two local powers coalesce.

\paragraph{Normalization.}
Set $U=\sqrt D\,R$, $u=1/z$, $v=\kappa z$ and
$Y_s=(U/\sqrt s,\partial_{\ln s}(U/\sqrt s))^{\mathsf T}$ for $s=z$ or $v$.
The horizon column $Y_i$ uses $s=z$ and $R=\e^{-\ii\kappa z}(z-1)^{-\ii h/2}(z+1)^{-\ii(S-L)/2}F(z-1)$ with $F(0)=1$. The incident column $Y_o$ uses $s=v$ and $U\sim\e^{-\ii v}(2\ii v)^{-\ii\eta}$. Powers use principal logarithms. At $z_m=\kappa^{-1/2}$, $v_m=\sqrt\kappa$ put
\[
 \mathcal D=\frac{\det(Y_i(z_m),Y_o(v_m))}
 {-2\ii\nu I_-O_+\kappa^{-\ii\nu}} .
\]
The two coordinate conventions differ by a scalar. The divisor is nonzero for $\nu>0$, so this tests exact linear dependence. For either column the system in $\ln z$ has matrix
\[
 \mathcal A(u,v)=\begin{pmatrix}0&1\\-b&0\end{pmatrix},\qquad
 b=v^2-\tfrac14+\frac{2\eta v+C}{1-u^2}+\frac{(L+Su)^2+u^2}{(1-u^2)^2}.
\]
The inner and outer models set $v=0$ and $u=0$, respectively.

\paragraph{End data.}
At $z=2$ the inner error is $O(\kappa)$ even at $\nu=0$. The recurrence in (F3) has divisors $2(n+1)(n+1-\ii h)$, with modulus at least $2(n+1)^2$. The two previous multipliers are bounded by $1/2+O(1/n)$ and $O(1/n)$ uniformly also on a small complex $\kappa$-disc. Thus the geometric majorant holds there for the series and gives convergence of its spatial derivative at $z=2$. Analyticity in $\kappa$ gives the estimate.

For $v\ge1$ the potential in $U_{vv}+V U=0$ differs from $V_0=1+2\eta/v+(\tfrac14+\nu^2)/v^2$ by $O(\kappa v^{-3})$. The model basis consists of $W_{-\ii\eta,\ii\nu}(2\ii v)$ and its conjugate, with Wronskian $2\ii\e^{\pi\eta}$. Beyond a common radius $V_0\ge1/2$. The derivative of $|U_v|^2+V_0|U|^2$ equals $V_0'|U|^2$ with $V_0'=O(v^{-2})$. Integrating from infinity and then across a compact interval bounds the basis and its inverse uniformly, including at $\nu=0$. The integrated perturbation in this basis is $O(\kappa)$. Volterra iteration from the incident vector has terms bounded by $(K\kappa)^n/n!$, giving continuous data and error $O(\kappa)$ at $v=1$.

\paragraph{Propagation.}
Use $x=\ln(z/2)$ inside and $x=-\ln v$ outside, increasing towards the match. Each model generator differs from $\pm\mathcal A(0,0)$ by $O(\e^{-x})$. The additional exact perturbations are $O(\kappa z)$ and $O(\kappa/v)$ respectively, each of integral $O(\sqrt\kappa)$ up to the match. For $\nu$ separated from zero the free flow is bounded and Gronwall gives bounded transitions for both systems. For small $\nu$ the free bound on $y\le x$ is $K(1+x-y)$ since $|\sin(\nu t)|/\nu\le t$ for $t\ge0$. With $P$ the full perturbation from the free generator, variation of constants for the transition $G$ gives
\[
 \frac{\norm{G(x,y)}}{1+x-y}\le K+K\int_y^x(1+t-y)\norm{P(t)}
 \frac{\norm{G(t,y)}}{1+t-y}\dd t .
\]
The weighted integral of $\norm P$ is bounded by $K[1+(1+N)\sqrt\kappa]$. Thus $G=O(1+x-y)$. At the match the data error costs $O(N\kappa)$ and the integrated difference of generators costs $O(N^2\sqrt\kappa)$ by Duhamel's formula, one transition bound on each side. For $\nu$ separated from zero the total is $O(\sqrt\kappa)$.

\paragraph{Connection coefficients.}
By the hypergeometric and Whittaker formulas in \cite[Sect.~4]{T}, the leading model columns are
$\sum_\pm I_\pm p_\pm(z_m)$ and $\sum_\pm O_\pm p_\pm(v_m)$,
where $p_\pm(s)=s^{\pm\ii\nu}(1,\pm\ii\nu)^{\mathsf T}$. For each power the error before multiplication by its coefficient is $O(\sqrt\kappa)$ in both entries uniformly down to $\nu=0$. Indeed, in $u$ or $v$ the scalar Frobenius divisors $n(n\pm2\ii\nu)$ have modulus at least $n^2$ for $n\ge1$. For the analytic part $b-\nu^2=\sum_{j\ge1}b_j t^j$ of either model choose $r>0$ with $\sum_{j\ge1}|b_j|r^j<1/2$ uniformly. Induction bounds the coefficients of the unit series by $r^{-n}$, so the remainder and its logarithmic derivative are $O(t)$ for $0<t\le r/2$.

In \eqref{critical} all four connection coefficients have magnitude comparable to $1/\nu$, by the simple pole of $\Gamma$ at zero. The columns are $O(N)$ and the total error per column is $O(N^2\sqrt\kappa)$. Thus the determinant error is $O(N^3\sqrt\kappa)$ and the divisor has magnitude comparable to $N$. Expanding the leading determinant gives \eqref{critical}. On compact positive $\nu$-intervals all four coefficients and their reciprocals are bounded, giving \eqref{match} instead.

\section{The common lock}\label{sec:lock}
\subsection{A necessary bound}
\begin{theorem}\label{thm:lock}
Let \eqref{rad} have silent solutions for a sequence of parameters with $\kappa\to0$ and $L,S,\eta$ bounded. Then
\begin{equation}\label{lock}
 \liminf J\,\ln^2(1/\kappa)\ge\pi^2 .
\end{equation}
In particular, if $J=J_*+O(\kappa)$ for a real constant $J_*$, then $J_*>0$.
\end{theorem}
\begin{proof}
Put $N=\ln(1/\kappa)$ and $\mathcal E=J+2\kappa\eta$. Since $(\mathcal E-J)N^2=2\eta\kappa N^2\to0$, it suffices to bound $\mathcal E N^2$. Restrict to the indices with $\mathcal E\le\pi^2/N^2$. The remaining indices already satisfy the desired energy bound.
 Then $J$ and hence $C$ are bounded too. By (F1) and the bound on $\eta$ there is a constant $h_0>0$ with $h\ge h_0$.

Let $x=\ln s$ and $\varphi(x)=s^{1/2}Y(s)$. Then $|Y|^2\dd s=|\varphi|^2\dd x$ and $|sY'+\half Y|^2\dd s=|\varphi'|^2\dd x$. Normalize $\int_{-\infty}^\infty|\varphi|^2\dd x=1$. By \eqref{energy},
\begin{equation}\label{budget}
 \mathcal E\ge h_0|A_0|^2+\int_{-\infty}^\infty\bigl(|\varphi'|^2+\kappa^2\e^{2x}|\varphi|^2\bigr)\dd x .
\end{equation}
Let $K$ denote constants that do not depend on the member of the sequence.

\emph{Left end.} With the normalization of Section~\ref{sec:uniform} the constant modulus of the first power cancels, so
\[
 \frac{|Y(s)|}{|A_0|}=\exp\bigl(-\kappa s+\tfrac12(S-L)\arg(2-\ii s)\bigr)|F(-\ii s)|\le K,\qquad 0<s\le1 .
\]
Indeed $S-L$ is bounded and (F3) sums to at most four times its uniform coefficient constant. So $|\varphi(0)|^2\le K|A_0|^2\le K/N^2$ and $\int_{-\infty}^0|\varphi|^2\dd x=\int_0^1|Y|^2\dd s\le K/N^2$ by \eqref{budget}.

\emph{Right end.} For $x\ge N$ we have $\kappa\e^x\ge1$. So $\int_N^\infty|\varphi|^2\dd x\le\mathcal E\le K/N^2$, and there is a point $x_2\in[N,N+1]$ with $|\varphi(x_2)|^2\le K/N^2$.

\emph{Middle.} On $[0,x_2]$ the integral of $|\varphi|^2$ is at least $1-K/N^2$. Let $w$ be the linear function with $w=\varphi$ at both ends. Then $|w|\le K/N$ and $\norm w\le KN^{-1/2}$ in $L^2(0,x_2)$. The function $\varphi-w$ vanishes at both ends, and $\int|\varphi'-w'|^2=\int|\varphi'|^2-|\varphi(x_2)-\varphi(0)|^2/x_2\le\mathcal E$. The lowest Dirichlet eigenvalue of the interval gives
\[
 \mathcal E\ge\frac{\pi^2}{x_2^2}\,\norm{\varphi-w}^2\ge\frac{\pi^2}{(N+1)^2}\bigl(1-KN^{-1/2}\bigr)^2 .
\]
Hence $\liminf\mathcal EN^2\ge\pi^2$. For the last statement, $J>0$ gives $J_*\ge0$, and $J_*=0$ would mean $J=O(\kappa)$, which contradicts \eqref{lock}.
\end{proof}
In words, a silent wave must fit at least half a period of an oscillation into the logarithmic distance between the scale of the horizons and the scale $1/p$.

\subsection{Sequences of exact zeros}
\begin{theorem}\label{thm:ladder}
Let $L,S,\eta,C$ be continuous functions of $(\kappa,u)$, $0<\kappa<\kappa_0$, $u\in[u_-,u_+]$, that differ from continuous limits $L_0(u),\dots,C_0(u)$ by $O(\kappa)$ uniformly. Suppose that $J_0=C_0+L_0^2-\frac14=\nu_0^2>0$ does not depend on $u$, and that $\Sigma_0(u)$, formed with the limits and $\nu_0$, has exactly one zero $u_*\in(u_-,u_+)$ and changes sign there. Then there are $\kappa_n\downarrow0$ and $u_n\to u_*$ for which \eqref{rad} has a silent solution, and $\kappa_{n+1}/\kappa_n\to\e^{-\pi/\nu_0}$.

Under the same convergence and positivity assumptions, even without assuming a crossing, if silent solutions exist for $\kappa\to0$ and $u\to u_\infty$, then $\Sigma_0(u_\infty)=0$.
\end{theorem}
\begin{proof}
For small $\kappa$ put $\nu=\sqrt J=\nu_0+O(\kappa)$. Since $\kappa\ln\kappa\to0$, \eqref{match} becomes
\[
 \mathcal D=\rho_0(u)-\kappa^{2\ii\nu_0}+o(1)
\]
uniformly in $u$, where $\rho_0(u)$ is $\rho$ at the limits. This proves the converse statement, because $|\kappa^{2\ii\nu_0}|=1$ and $|\rho_0|=1$ is equivalent to $\Sigma_0=0$ by \eqref{mod}.

Since $\rho_0$ has no zeros there is a continuous $\psi(u)=\arg\rho_0(u)$. Set $\ln\kappa=(\psi(u)+\tau-2\pi n)/(2\nu_0)$ with $|\tau|\le1$. As $n\to\infty$, $\e^{-\ii\psi}\mathcal D$ converges uniformly on the rectangle $[u_-,u_+]\times[-1,1]$ to $g(u,\tau)=|\rho_0(u)|-\e^{\ii\tau}$. For $u=u_\pm$ we have $|\rho_0|\ne1$, with opposite signs of $|\rho_0|-1$. For $\tau=\pm1$ the number $\e^{\ii\tau}$ is not real. So $g\ne0$ on the boundary, and its winding number there is $\pm1$. Indeed, deform the imaginary part to $-\tau$, then the real part to the linear interpolation of $|\rho_0(u_\pm)|-1$. Neither homotopy crosses zero on the boundary. For large $n$ the winding number of $\e^{-\ii\psi}\mathcal D$ is the same, which gives an exact zero $(u_n,\tau_n)$ inside. The only zero of $g$ is $(u_*,0)$, so $u_n\to u_*$ and $\tau_n\to0$ by compactness. Then $\ln\kappa_{n+1}-\ln\kappa_n\to-\pi/\nu_0$.
\end{proof}

\section{The slow door}\label{sec:slow}
Fix the hole, $\mu$, $\ell$ and $m$, and write
\begin{equation}\label{beta}
 qQ=\omega-\beta p .
\end{equation}
Then \eqref{dict} gives $L=\omega+\beta p$, $\eta=p+\beta\omega$ and $f=L-\eta=(\omega-p)(1-\beta)$. So (F1) implies $\beta<1$. As $p\to0$, $\omega\to\mu$. The condition $h>0$ bounds $\beta p$ from below, since $\eps h=(1+\eps)L-Q^2\omega-jm$. So $L$, $S$ and $C$ stay bounded along silent waves. But $\eta$ might tend to $-\infty$. This is the only case that needs an extra argument.

\subsection{A bound on the detuning}
\begin{lemma}\label{lem:trace}
Let $\tau$ be the trace of the monodromy matrix of \eqref{rad} along a circle around both points $z=\pm1$. If \eqref{rad} has a silent solution, then
\begin{equation}\label{trace}
 \tau=\frac1H+\frac1B-A\,\frac{1-HB}{HB} .
\end{equation}
\end{lemma}
\begin{proof}
For a solution $\psi$ on a real interval without singular points let $\Phi(\psi)=-\im(\bar\psi D\psi')$, which is constant. Scale the silent solution $\psi$ to $\Phi(\psi)=1$ on $(1,\infty)$. Put $w(\psi_1,\psi_2)=D(\psi_1\psi_2'-\psi_1'\psi_2)$. Then $w(\psi,\bar\psi)=2\ii\,\Phi(\psi)$.

Continue $\psi$ and $\bar\psi$ from $(1,\infty)$ through the lower half-plane to $(-\infty,-1)$, and call the results $\psi_L,\chi_L$. The equation is real, so the continuations of $\psi$ and $\bar\psi$ through the upper half-plane are $\bar\chi_L$ and $\bar\psi_L$. Hence $\tau$ is the trace of the matrix that expresses $(\psi_L,\chi_L)$ in terms of $(\bar\chi_L,\bar\psi_L)$. Reversing the loop would give the same trace since its determinant is one. Since $w$ is preserved, its diagonal entries are $w(\psi_L,\bar\psi_L)/2\ii$ and $w(\bar\chi_L,\chi_L)/2\ii$. Therefore
\begin{equation}\label{tt}
 \tau=\Phi(\psi_L)-\Phi(\chi_L) .
\end{equation}

For each fixed $\kappa>0$, write $\sqrt D\,\psi$ as a constant times $\e^{-\ii\kappa z}z^{-\ii\eta}u(z)$ with $\sqrt D\sim z$ and $-\pi\le\arg z\le0$ at large radius. The integrating factor $g=\e^{-2\ii\kappa z}z^{-2\ii\eta}$ satisfies
\[
 |g(z-\ii t)/g(z)|\le\e^{2\pi|\eta|-2\kappa t},\qquad |z-\ii t|^2\ge |z|^2+t^2\qquad(t\ge0).
\]
The remaining potential is $O(|z|^{-2})$. Integrating vertically for $u'$ and then for $u-1$ as in \cite[Lemma~3.1]{T} gives operator bounds $K/|z|^2$ and $K/|z|$, respectively, on bounded $u$. For large radius this is a contraction, analytic inside and continuous up to both edges. It gives $u=1+O(1/z)$, $u'=O(|z|^{-2})$ and agrees with the incident line by uniqueness on the positive axis. No uniformity in $\kappa$ is used here.
On the negative axis $|z^{-\ii\eta}|^2=\e^{-2\pi\eta}$. So $\Phi(\psi_L)=A$.

For $\Phi(\chi_L)$ stop first in $(-1,1)$. There $\psi$ has become $Y=\e^{-\pi h/2}y$, where $y=(1-z)^{-\ii h/2}G$ and $G$ is analytic at $z=1$, and $\bar\psi$ has become $\e^{\pi h/2}\bar y=\e^{\pi h}\bar Y$. These factors follow from $\arg(z-1)=-\pi$ for both continuations, whose local powers have opposite signs. Their proportionality on the interior interval follows by uniqueness. Near $z=1$, $D\psi'=-\ii h\psi(1+o(1))$ on both sides. So $\Phi(Y)=\e^{-\pi h}=:\theta$. Now apply the argument for \eqref{tt} to the point $z=-1$ alone, starting from $Y$, for which $w(Y,\bar Y)=2\ii\theta$. Let $\bar Y$ continue to $\xi_L$. The indices at $z=-1$ are $\pm\frac{\ii}2(L-S)$. Even when they coincide the trace is determined by the two eigenvalues. Hence
\[
 2\cosh\pi(L-S)=\theta^{-1}\bigl(\Phi(\psi_L)-\Phi(\xi_L)\bigr) .
\]
Since $\chi_L=\theta^{-1}\xi_L$, we get $\Phi(\chi_L)=\theta^{-2}\bigl(A-2\theta\cosh\pi(L-S)\bigr)$. Insert this in \eqref{tt} and use $\theta^2=HB$ and $2\theta^{-1}\cosh\pi(L-S)=H^{-1}+B^{-1}$.
\end{proof}

\begin{lemma}\label{lem:beta}
On a fixed hole, $\beta$ stays bounded along silent waves with $p\to0$.
\end{lemma}
\begin{proof}
Assume $\beta\to-\infty$ on a subsequence. Then $\eta\to-\infty$ and $A\to\infty$. The numbers $L,S,C,\kappa$ are bounded, and so is $\kappa\eta=\eps(\omega L-\mu^2)$. On the circle $|z|=2$ the system for $(R,DR')$ has bounded coefficients, so $\tau$ is bounded by Gronwall's inequality. By \eqref{trace}, $(1-HB)/(HB)=\e^{2\pi h}-1=O(1/A)$, and so $h\to0$.

On the other hand, \eqref{dict} gives
\begin{equation}\label{Eh}
 J+2\kappa\eta=L^2+2\eps\omega h-\mu^2r_+^2-\lambda-\tfrac14 .
\end{equation}
The left side is positive by \eqref{energy}. We claim that $L^2-\lambda\le(\omega+p)^2+j^2p^2$. If $L\ge0$, this follows from $L=\omega+\beta p<\omega+p$ and $\lambda\ge-j^2p^2$. If $L<0$, use $(1+\eps)L=\eps h+(1-\eps^2)\omega-j(j\omega-m)$. The first two terms are positive. Thus $(1+\eps)|L|<j(j\omega-m)\le |j|\,|j\omega-m|$, which rules out $j=0$ in this case and gives $|L|\le |j\omega-m|$, and \eqref{Lam} gives $L^2-\lambda\le j^2p^2$. Hence
\begin{equation}\label{hlow}
 2\eps\omega h>\tfrac14+\mu^2r_+^2-(\omega+p)^2-j^2p^2\longrightarrow\tfrac14+\mu^2(r_+^2-1)>0 ,
\end{equation}
which contradicts $h\to0$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:slow}}
\emph{Necessity.} Let silent waves with $p\to0$ be given. By Lemma~\ref{lem:beta}, $\beta$ is bounded. So $L,S,\eta$ are bounded, $\kappa=\eps p\to0$, and with $g=1-Q^2=j^2+\eps^2$
\begin{equation}\label{slowlim}
 L=\mu+O(p),\quad S=S_0+O(p),\quad S_0=\frac{g\mu-jm}\eps,\quad \eta=\beta\mu+O(p),\quad J=g\mu^2-(\ell+\half)^2+O(p).
\end{equation}
The value of $J$ uses that the terms with $jm\omega$ cancel in $C$. Theorem~\ref{thm:lock} gives $g\mu^2>(\ell+\half)^2$, which is \eqref{slowcond}. Equality is excluded.

\emph{Sufficiency.} Assume \eqref{slowcond} and use $u=\beta$ as the free parameter. The limits are $H=\e^{-2\pi\mu}$, $B=\e^{-2\pi S_0}$ and $A=\e^{-2\pi\beta\mu}$, and $\nu_0=\nu$. First, $S_0>0$, because $g\mu>\sqrt g(\ell+\half)>|j|\,|m|$. So $HB<1$, and $\Sigma_0$ in \eqref{mod} is linear in $A$ with positive slope. It changes sign once, at
\begin{equation}\label{Astar}
 A_*=\frac{H+B+2HB\cosh2\pi\nu}{1-HB},\qquad \beta_*=-\frac{\ln A_*}{2\pi\mu} .
\end{equation}
Theorem~\ref{thm:ladder} applies. Since $\kappa=\eps p$ with fixed $\eps$, the ratio of the momenta is as stated.

\emph{The field charge.} We claim $0<\beta_*<1$. From \eqref{Astar}, $A_*>H$, so $\beta_*<1$. Next, $\mu>\half$ by \eqref{slowcond}, and
\[
 S_0^2-\nu^2=\frac{g(j\mu-m)^2}{\eps^2}+(\ell+\half)^2-m^2\ge\tfrac14 ,
\]
so $S_0>\half$. Also $\nu<\mu$ gives $2HB\cosh2\pi\nu<B(1+H^2)$. With $H,B<\e^{-\pi}$ the numerator in \eqref{Astar} is smaller than the denominator. So $A_*<1$ and $\beta_*>0$.

By the converse part of Theorem~\ref{thm:ladder} every limit point of $\beta$ along silent waves with $p\to0$ equals $\beta_*$. Hence $qQ=\omega-\beta p\to\mu$. If $q$ is fixed, this forces $qQ=\mu$. But then $\beta=(\omega-\mu)/p=p/(\omega+\mu)\to0\ne\beta_*$. So no such sequence exists.\qed

\section{The cold door}\label{sec:cold}
\subsection{Proof of Theorem~\ref{thm:cold}}
\emph{Necessity.} Let silent waves with $\eps\to0$ and bounded $2\pi h=(\omega-q\Phi_H)/T_H$ be given. By \eqref{price} with $j=0$,
\[
 \omega=\frac{qQ}{r_+}+\frac{\eps h}{r_+^2}=q+O(\eps) .
\]
If $q<\mu$, the wave does not propagate for small $\eps$. If $q=\mu$, then $L\to\mu$ and $S=h-L$ stays bounded. Directly from \eqref{dict} and \eqref{J}, $J\to-(\ell+\half)^2<0$, contradicting (F2) without needing a bound on $\eta$. So let $q>\mu$ and $p_0=\sqrt{q^2-\mu^2}$. Then $\kappa=\eps p$ with $p=p_0+O(\eps)$, and
\begin{equation}\label{coldlim}
 L=q+O(\eps),\quad S=h-L,\quad \eta=p_0+O(\eps),\quad C=-\mu^2-\ell(\ell+1)+O(\eps),\quad J=\nu^2+O(\eps).
\end{equation}
All exponents are bounded, and $O(\eps)=O(\kappa)$. Theorem~\ref{thm:lock} gives $\nu^2>0$.

\emph{Sufficiency.} For $j=0$ the definition of $S$ reads $\omega=(qQ+\eps S)/(1+\eps^2)$. Use $\eps$ and $u=S$ as parameters. For $S$ in a compact interval and small $\eps$, $\kappa=\eps p(\eps,S)$ is a smooth increasing function of $\eps$, so $(\kappa,S)$ can be used instead. The limits are $H=\e^{-2\pi q}$, $A=\e^{-2\pi p_0}$ and $B=\e^{-2\pi S}$. Now $\Sigma_0$ is linear in $B$,
\[
 \Sigma_0=(A-H)-B\,(1+AH+2H\cosh2\pi\nu),
\]
and $A>H$ because $p_0<q$. It changes sign once, at
\begin{equation}\label{Bstar}
 B_*=\frac{A-H}{1+AH+2H\cosh2\pi\nu},\qquad S_*=-\frac{\ln B_*}{2\pi}>p_0 .
\end{equation}
Theorem~\ref{thm:ladder} gives the sequence. Since $p\to p_0$, $\eps_{n+1}/\eps_n$ has the same limit as $\kappa_{n+1}/\kappa_n$. Moreover
\begin{equation}\label{coldasy}
 \omega_n=q+\eps_nS_*+o(\eps_n),\qquad \frac{\omega_n-q\Phi_H}{T_H}\to2\pi(q+S_*).\qquad\qed
\end{equation}

\subsection{Rotating holes}
\begin{proposition}\label{prop:rot}
Fix $j$ with $|j|<1$, a field with $q,\mu>0$ and indices $\ell,m$. Let $Q=\sqrt{1-j^2-\eps^2}$, $Q_0=\sqrt{1-j^2}$ and
\[
 \omega_0=\frac{jm+qQ_0}{1+j^2},\quad p_0=\sqrt{\omega_0^2-\mu^2},\quad L_0=2\omega_0-qQ_0,\quad \eta_0=\frac{\omega_0L_0-\mu^2}{p_0} ,
\]
where we assume $\omega_0>\mu$. Let $\lambda_0$ be the value of $\lambda$ at $(\omega_0,p_0)$. Silent waves with $\eps\to0$ and bounded $(\omega-m\Omega_H-q\Phi_H)/T_H$ exist if and only if
\begin{equation}\label{rotcond}
 \nu^2=L_0^2-\mu^2-\lambda_0-\tfrac14>0\qquad\text{and}\qquad L_0>\eta_0 .
\end{equation}
They then contain a sequence with $\eps_{n+1}/\eps_n\to\e^{-\pi/\nu}$.
\end{proposition}
\begin{proof}
Bounded $h$ in \eqref{price} gives $\omega=\omega_0+O(\eps)$ and $p=p_0+O(\eps)$. By the min--max principle $|\Lambda_{\ell m}(p)-\Lambda_{\ell m}(p_0)|\le j^2|p^2-p_0^2|$. Hence
\[
 L=L_0+O(\eps),\quad S=h-L,\quad \eta=\eta_0+O(\eps),\quad
 C=-\mu^2-\lambda_0+O(\eps),\quad J=\nu^2+O(\eps).
\]
Here $\eps=O(\kappa)$, so Theorem~\ref{thm:lock} gives $\nu^2>0$. Use $\omega=(jm+qQ+\eps S)/(1+j^2+\eps^2)$. With $S$ in any compact interval, $\partial_\eps(\eps p)\to p_0>0$ uniformly. Thus the expansions hold in the variables $(\kappa,S)$. At a limit point of $S$, the converse in Theorem~\ref{thm:ladder} gives $A-H=B(1+AH+2H\cosh 2\pi\nu)>0$ with the limiting parameters. This requires $L_0>\eta_0$. Conversely \eqref{rotcond} gives the single sign change at $S_*>\eta_0$ by \eqref{Bstar} with these parameters. Theorem~\ref{thm:ladder} applies and $p\to p_0$ transfers the ratio to $\eps$.
\end{proof}
For $j=0$ the second condition in \eqref{rotcond} holds automatically, since $\mu>0$. In general it does not follow from the first. For $j=399/401$, $Q_0=40/401$, $q=\frac32$, $\mu=1$, $\ell=m=4$ the upper bound in \eqref{Lam} gives
$\nu^2\ge L_0^2-5/4-20-j^2\omega_0^2+8j\omega_0>7$.
Also $L_0>4$ and $\omega_0+p_0<2.08+1.83<4$. Thus
$\eta_0-L_0=[L_0-(\omega_0+p_0)]/[p_0(\omega_0+p_0)]>0$ (about $0.01514$).

\subsection{Any prescribed speed}
\begin{proposition}\label{prop:speed}
Fix $p>0$, $\mu>0$ and $\ell$, and let both the nonrotating hole and the field charge vary. Silent waves with this momentum, $\eps\to0$ and bounded $(\omega-q\Phi_H)/T_H$ exist if and only if $p>\ell+\half$.
\end{proposition}
\begin{proof}
Now $\omega$ is fixed and $L=(1-\eps^2)\omega+\eps S=\omega+O(\eps)$, $\eta=p+O(\eps)$, $J=p^2-(\ell+\half)^2+O(\eps)$. The rest is as above, with $q$ replaced by $\omega$ and $p_0$ by $p$.
\end{proof}
Every speed $v\in(0,1)$ is possible here. Take $p>\ell+\half$ and $\mu=p\sqrt{v^{-2}-1}$. Since $\mu\sqrt{1-Q^2}=\mu\eps\to0$, these waves lie far below the threshold \eqref{slowcond}. So \eqref{slowcond} is a threshold for arbitrarily slow waves on a fixed hole. It is not a condition for silence in general.

\section{The borderline}\label{sec:border}
The rate in the last assertion of Theorem~\ref{thm:lock} matters. If the charge varies with the hole, even the constant in \eqref{lock} can be approached.
\begin{proposition}[Sharpness]\label{prop:border}
Fix $j=\ell=m=0$, $\mu=1$, and put $q(a)=\sqrt{5/4+a^2}$. For each sufficiently small $a>0$ one can choose a nonrotating hole with $Q=\sqrt{1-\eps^2}$ and a silent wave of bounded thermal detuning such that, as $a\downarrow0$,
\begin{equation}\label{sharp}
 \ln\kappa=-\pi/a+w_c+o(1),\qquad S\to S_c,\qquad
 J\to0,\qquad J\ln^2(1/\kappa)\to\pi^2 .
\end{equation}
Here $w_c,S_c$ are finite constants specified below.
\end{proposition}
\begin{proof}
Write $q_c=\sqrt5/2$ and prescribe $\ln\kappa=-\pi/a+w$ for $(S,w)$ in a fixed compact set. As in Section~\ref{sec:cold}, the map $\eps\mapsto\eps p$ has derivative at zero $\sqrt{1/4+a^2}$, uniformly positive. It gives a unique small positive $\eps=O(\kappa)$ depending continuously on the parameters. Using \eqref{coldlim} uniformly yields
\[
 L=q_c+O(a^2+\kappa),\qquad \eta=\half+O(a^2+\kappa),\qquad
 J=a^2+O(\kappa),\qquad \nu=\sqrt J=a+O(\kappa/a).
\]
Hence $\nu N\to\pi$. In \eqref{rho} the poles at zero cancel by $\Gamma(z)=\Gamma(1+z)/z$, so $\rho$ is analytic in $\nu$ near zero and $\rho(L,S,\eta,0)=1$. Put $R_*(S)=\partial_\nu\rho(q_c,S,\half,0)$. We have
\[
 \rho=1+aR_*(S)+o(a),\qquad
 2\ii\nu\ln\kappa=-2\pi\ii+2\ii aw+O(\kappa/a^2).
\]
All remainders are uniform. By \eqref{critical},
\[
 a^{-1}\mathcal D\longrightarrow R_*(S)-2\ii w .
\]
To locate its zero, differentiate \eqref{mod} at $\nu=0$. With $H=\e^{-2\pi q_c}$, $A=\e^{-\pi}$ and $B=\e^{-2\pi S}$ this gives
\[
 \re R_*(S)=-2\pi\,\frac{A-H-B(1+AH+2H)}{(1+H)(1+B)(1+A)} .
\]
Since $A>H$, its unique zero is simple and occurs at
\[
 S_c=-\frac{1}{2\pi}\ln\frac{A-H}{1+AH+2H},\qquad
 w_c=\tfrac12\im R_*(S_c).
\]
The real Jacobian determinant of the limiting map at this point is $-2\re R_*'(S_c)\ne0$. Choose a small closed disc around it. The limiting boundary winding is $\pm1$, preserved for small $a$ by uniform convergence. Thus there is an exact zero inside for each such $a$. Any choices in the disc converge to the unique limiting zero by compactness. Since $h=L+S$ stays bounded, this proves \eqref{sharp}.
\end{proof}
Numerically $S_c\simeq0.503599299$ and $w_c\simeq-2.038847458$. This sharpness concerns a limit along changing fields. The single field with $q=q_c$ remains excluded by Theorem~\ref{thm:cold}.

\begin{remark}\label{rem:general}
The choices $\ell=0$ and $\mu=1$ are only for definiteness. For any $\mu>0$ and $\ell\ge0$ put $p_c=\ell+\half$, $q_c=\sqrt{\mu^2+p_c^2}$ and $q(a)=\sqrt{q_c^2+a^2}$. Then $L\to q_c$, $\eta\to p_c$ and $J=a^2+O(\kappa)$. The proof applies with $H=\e^{-2\pi q_c}$ and $A=\e^{-2\pi p_c}$, because it uses only $A>H$. So the constant $\pi^2$ is sharp for every mass and angular index. Differentiating $\ln\rho$ also gives $w_c$ explicitly, with Euler's constant $\gamma$ and the digamma function $\psi$:
\[
 R_*(S)=-2\ii\Bigl[\ln4+\tfrac{\ii\pi}2+4\gamma+\psi(\half-\ii S)+\psi(\half-\ii q_c)+\psi(\half+\ii p_c)\Bigr].
\]
Since $J=a^2+O(\kappa)$ and $\ln(1/\kappa)=\pi/a-w_c+o(1)$,
\begin{equation}\label{rate}
 \frac{J\ln^2(1/\kappa)}{\pi^2}=1-\frac{2w_c}{\pi}\,a+o(a) .
\end{equation}
\end{remark}

\section{Numerical illustrations}\label{sec:num}
\paragraph{A certified zero.} Take $q=\frac32$, $\mu=1$, $\ell=m=0$, $j=0$. Here the limiting $\nu$ is 1. A silent wave exists at
\begin{equation}\label{first}
 \eps=0.01509154317844\ldots,\qquad \omega=1.51742002174250\ldots,\qquad p/\omega=0.752131271514\ldots
\end{equation}
An interval computation, summarized in Appendix~\ref{app:cert}, proves that a square of half-width $10^{-64}$ in $(\eps,S)$ around a centre with these first digits contains exactly one zero, and that it is simple. The hole has $Q\simeq0.99988612$. The three angles $\arccos\e^{-\pi a}$ of \cite{T}, $a=h,f,d$, add up to $183.675^\circ$, where more than $180^\circ$ is required, and $2\pi h=17.112$ exceeds the bound $16.023$ in (F1). With this hole and field fixed, the computed reflected flux fractions at $1.01\omega$ and $0.99\omega$ are about $2.0\times10^{-6}$ and $5.7\times10^{-4}$, respectively (\texttt{echo\_offsets.py}).

\begin{table}[!ht]
\centering\small
\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}rllll@{}}\toprule
\multicolumn{5}{@{}l}{\emph{Cold door.} One field, $q=\frac32$, $\mu=1$, $\ell=0$, on nonrotating holes. Predicted ratio $0.04321392$.}\\\midrule
& $\eps$ & $\omega$ & ratio & $S$\\
1 & $1.5091543\times10^{-2}$ & 1.5174200217 & & 1.1885098\\
2 & $5.3443544\times10^{-4}$ & 1.5006094717 & 0.03541291 & 1.1416056\\
3 & $2.2802863\times10^{-5}$ & 1.5000259935 & 0.04266720 & 1.1399761\\
4 & $9.8463470\times10^{-7}$ & 1.5000011224 & 0.04318031 & 1.1399066\\
5 & $4.2548063\times10^{-8}$ & 1.5000000485 & 0.04321203 & 1.1399036\\
6 & $1.8386643\times10^{-9}$ & 1.5000000021 & 0.04321382 & 1.1399035\\\midrule
\multicolumn{5}{@{}l}{\emph{Slow door.} One hole, $Q=0.6$, $j=0$, with $\mu=\frac32$, $\ell=0$. Predicted ratio $0.05614075$.}\\\midrule
& $p$ & speed $p/\omega$ & ratio & $\beta$\\
1 & $3.1535911\times10^{-2}$ & 0.0210192960 & & 0.7766706\\
2 & $1.5265776\times10^{-3}$ & 0.0010177179 & 0.04840759 & 0.7781090\\
3 & $8.4738255\times10^{-5}$ & 0.0000564922 & 0.05550865 & 0.7781759\\
4 & $4.7532057\times10^{-6}$ & 0.0000031688 & 0.05609280 & 0.7781796\\
5 & $2.6683238\times10^{-7}$ & 0.0000001779 & 0.05613735 & 0.7781799\\
6 & $1.4980110\times10^{-8}$ & 0.0000000100 & 0.05614052 & 0.7781799\\
\bottomrule
\end{tabular*}
\caption{Numerical silent waves near both limits. Only the first cold row is certified. The last column tends to $S_*=1.1399035$ and $\beta_*=0.7781799$. The numbering starts at the first member found near the predicted limit and does not exclude others.}
\label{tab:doors}
\end{table}

\paragraph{Two ladders.} Table~\ref{tab:doors} lists silent waves of both kinds. They were found by Newton iteration from the prediction of Theorem~\ref{thm:ladder} with a 60-digit solver, without interval bounds. The computed reflected amplitudes are below $10^{-50}$. Direct integration along $|z|=2$ agrees with the trace formula \eqref{trace} to 38 digits at four silent waves. Further sequences treat $\ell=1$, rotation and $m\ne0$. Using the exported high-precision coordinates without refitting, a separate normal-form integration gives reflected amplitudes below $2\times10^{-54}$ at all 33 ladder and four borderline points. These residuals are numerical checks only.

\paragraph{Approaching the bound.} For Table~\ref{tab:border} the offset $\ln\kappa+\pi/a$ runs from $-1.94419$ to $-2.03723$. As a further diagnostic, insert $a=0.0125$ directly into the limiting crossing \eqref{Bstar} and choose $\ln\kappa_{\rm pred}=[\arg\rho(q,S_*,p_0,a)-2\pi]/(2a)$ with principal argument. Without refitting, $\eps=\kappa_{\rm pred}/p_0$ and $S=S_*$ give $J N^2/\pi^2\simeq1.01629$ and a computed reflection magnitude below $3\times10^{-68}$. This diagnostic uses approximate parameters throughout. Newton iteration with the first solver was then carried down to $a=0.00625$ for $(\mu,\ell)=(1,0)$, $(2,1)$ and $(0.7,2)$, where $w_c\simeq-2.038847$, $-5.374720$ and $-6.511448$. In each case $S-S_c$ and $\ln\kappa+\pi/a-w_c$ shrink like $a^2$. At the last point $JN^2/\pi^2$ is $1.00813$, $1.02150$ and $1.02608$.

\begin{table}[!ht]
\centering\small
\begin{tabular}{@{}rlll@{}}\toprule
$a$ & $\eps$ & $S$ & $J\ln^2(1/\kappa)/\pi^2$\\\midrule
0.200 & $4.0047\times10^{-8}$ & 0.542778 & 1.26287\\
0.100 & $5.9466\times10^{-15}$ & 0.513665 & 1.13230\\
0.050 & $1.3449\times10^{-28}$ & 0.506134 & 1.06574\\
0.025 & $6.9291\times10^{-56}$ & 0.504234 & 1.03269\\\bottomrule
\end{tabular}
\caption{Numerical solutions near the branch in Proposition~\ref{prop:border}, with $q=\sqrt{5/4+a^2}$, $\mu=1$, $\ell=0$. The limiting parameter $a$ differs from $\sqrt J$ at nonzero gap. The last column tends to one along the constructed branch.}
\label{tab:border}
\end{table}

\begin{figure}[!ht]
\centering\includegraphics[width=\textwidth]{figures/fig1_doors.pdf}
\caption{(a) Ratios $p_{n+1}/p_n$ and $\eps_{n+1}/\eps_n$ in Table~\ref{tab:doors}. Dashed lines show the limits. (b) At $\mu=1$, charges above each open endpoint admit the cold sequence. The star marks the certified field. (c) Table~\ref{tab:border} and the predicted limit (open circle).}
\label{fig:doors}
\end{figure}

\section{Relation to earlier work}\label{sec:prior}
We make no priority claim. We distinguish the boundary conditions and quantities computed in the following comparisons.

\emph{The thresholds.} Chen, Sun and Tang \cite[(9)]{CST} study pair production of charged scalars in the near-horizon region of nearly extremal charged holes. Their condition for it, $(\mu^2-q^2)Q^2+(\ell+\half)^2<0$, becomes \eqref{coldcond} at $Q=1$. This agreement of limiting criteria involves different boundary problems. Pair production in the throat alone does not establish zero reflection for a wave incident from spatial infinity. In the near-horizon geometry \eqref{coldcond} says that the effective mass violates the stability bound of two-dimensional anti-de~Sitter space. The slow condition \eqref{slowcond} is the corresponding statement for the attractive inverse-square potential that a slow wave meets between the hole and the distance $1/p$.

\emph{Log-periodic behaviour.} Bredberg et al.\ \cite[(4.31)--(4.32)]{BHSS} find infinitely many oscillations of the absorption probability for nearly extremal Kerr holes. There the field is massless and the hole uncharged, and \cite[Cor.~6.1]{T} excludes exact silence. Plestid, Burgess and O'Dell \cite[(5.17)--(5.21)]{PBO} obtain total absorption at a geometric sequence of energies in an inverse-square model with tuned boundary data.

\emph{Scattering by nearly extremal charged holes.} Betzios, Papadoulaki and Zhou \cite[(3.15), (3.21), (3.26), (3.29), (3.33)]{BPZ} analyze the charged scalar scattering problem. Bonelli, Prieto-Varela and Tanzini \cite[(2.16), (2.21)--(2.23), (B.6)]{BPT} give connection coefficients in terms of a Nekrasov--Shatashvili function. In the latter convention the condition here is $C_{+-}=0$ with $C_{++}\ne0$ for the ingoing horizon solution. We did not identify in these passages a criterion for accumulation of such real zeros at fixed field and bounded thermal detuning.

\section{Open questions}
Are there silent waves on cold holes with unbounded $(\omega-q\Phi_H)/T_H$ that accumulate at extremality? Does a hole far from extremality carry silent waves below the threshold \eqref{slowcond}? Is there a version of Theorem~\ref{thm:lock} for waves with spin?

\appendix
\section{Certificate for the zero (\ref{first})}\label{app:cert}
We spell out the analytic bounds used with \texttt{certify.py} and \texttt{bounds.py}, following \cite[Appendix~A]{T}. Let $(\eps,S)=(\eps_b+x,S_b+y)$ with the exact decimal centre given by keys \texttt{e}, \texttt{S} in the first entry of \texttt{certificate/fixed.json}. Here $\omega=(3Q/2+\eps S)/(1+\eps^2)$, $Q=\sqrt{1-\eps^2}$ and $p=\sqrt{\omega^2-1}$.
Use the square roots positive at the centre. On the complex polydisc $|x|,|y|\le d_0=10^{-4}$ their arguments stay in the right half-plane. Evaluation on enclosing complex rectangles in \texttt{certify.py} gives
\begin{gather*}
 \re\kappa>0.017,\quad|\kappa|<0.018,\quad |L|<1.55,\quad |h|<2.75,\quad |\im h|<0.03,\\
 |S|<1.2,\quad \re\eta>1,\quad|\eta|<1.18,\quad |C|<1 .
\end{gather*}
For $t=p(r-r_+)$ put $P=t(t+2\kappa)$ and $U=\sqrt P R$. Then
\[
 U''+\mathcal V U=0,\qquad
 \mathcal V=1+\frac{2\eta(t+\kappa)+C}{P}+\frac{(Lt+\kappa h)^2+\kappa^2}{P^2}.
\]
We propagate the selected solution to $T=220$. A separate calculation controls the incident solution there. The enclosure run uses 260 decimal digits with independent analytic bounds for the omitted terms.

\paragraph{Initial tail.} At $t_0=0.003$ put $u=t/t_0$, $\rho=(1-\ii h)/2$ and $U=u^\rho\sum_{n\ge0}c_n u^n$, $c_0=1$. Define $A=(1+t/(2\kappa))^2$, $B=t^2 A\mathcal V$ as polynomials in $u$. Then
\[
 c_n=-\frac{\sum_{j=1}^{\min(4,n)}[A_j(\rho+n-j)(\rho+n-j-1)+B_j]c_{n-j}}{n(n-\ii h)} .
\]
For $n<40$ the program bounds $2^n|c_n|<10^5$. For $n\ge40$ the induction factor is bounded by
$\sum_{j=1}^4 2^j[|A_j|(1+4/40)^2+|B_j|/1600]/(1-0.03/40)<0.6$.
Consequently both initial omissions at degree 640 are below
$10^5\sum_{n>640}2^{-n}(1+(n+4)/t_0)<10^{-170}$. The balls are widened before propagation.

\paragraph{Transfer matrices at real sample points.} With step $d=\min(t/5,2,T-t)$, verified $d\ge0.0005$, use $s=t+d\zeta$. For $|\zeta|\le4$ one has $\re s\ge t/5\ge d$. Real $\kappa>0$ gives $|s+2\kappa|\ge\max(|s|,2\kappa)$, hence $|\mathcal V-1|\le2.36/|s|+10/|s|^2$. Thus $|d^2\mathcal V|<64$. In the state $(U,dU'/8)$ the generator in $\zeta$ has infinity norm at most 8. For either unit column the solution satisfies $|U|\le\e^{32}$. Cauchy's estimate bounds each discarded tail by
\[
 \e^{32}\sum_{n>371}(1+n/d)4^{-n}<10^{-175}.
\]
The script widens the four real matrix entries separately at each step. This avoids repeatedly expanding a single uncertain state inside the Taylor recurrence.

\paragraph{At infinity.} Write $U_{\rm in}=\e^{-\ii t}t^{-\ii\eta}J_{\rm in}$. It obeys
\[
 J_{\rm in}''-2\ii(1+\eta/t)J_{\rm in}'+W J_{\rm in}=0,\qquad
 W=\mathcal V-1-2\eta/t+(\ii\eta-\eta^2)/t^2.
\]
For $J_N=\sum_{j=0}^{400}b_j(T/t)^j$, $b_0=1$, multiply the residual by $t^2(1+2\kappa/t)^2$. Cancel orders 0 through 399 recursively. On the complex parameter rectangles the program bounds the absolute sum of coefficients 400--402 by $r_N=10^{-128}$, and $|J_N(T)|<2$, $|J_N'(T)|<1$.

On $t=T-\ii s$, $s\ge0$, $|1+2\kappa/t|\ge1-0.036/T$. The residual is at most $2r_N/|t|^2$. Direct substitution gives $|t^2W|<24$. For example,
\[
 t^2(\mathcal V-1-2\eta/t)=(C-2\kappa\eta+L^2)\frac{t}{t+2\kappa}
 +\frac{2\kappa LSt+\kappa^2(h^2+1)}{(t+2\kappa)^2}.
\]
The integrating factor $\e^{-2\ii t}t^{-2\ii\eta}$ has ratio at most $\exp[-(2-2|\eta|/T)u]\le\e^{-1.9u}$ over further descent $u$. Twice integrating the error with zero terminal data yields contraction constant $24\pi/(2\cdot1.9T)<0.1$ and forcing bounded by $2r_N\pi/(2\cdot1.9T)$. One integration bounds the derivative. Both errors are below $r_N$. Uniform iteration makes the selected data holomorphic and the same construction for increasing real $T$ selects the incident line.

\paragraph{A bound on the full polydisc.} Use the determinant
$F=U[J_{\rm in}'-\ii(1+\eta/T)J_{\rm in}]-U'J_{\rm in}$ at $T$ and let $F_N$ use $J_N$. On real $t>0$, complex parameters, $|\mathcal V-1|\le2.36/t+4/t^2$ since $|t+2\kappa|\ge t+0.034$. Indeed, $|(Lt+\kappa h)/(t+2\kappa)|\le\max(1.55,0.018\cdot2.75/0.034)=1.55$. Thus the coefficient of $t^{-2}$ is bounded by $1+2\cdot1.18\cdot0.018+1.55^2+(0.018/0.034)^2<4$. To $t=1$ the log-time state $(U,tU'/4)$ starts below $2\cdot10^6$ and grows at rate at most 4 in infinity norm, since $1+|t^2\mathcal V|/4<4$ there. Thereafter the free oscillator is unitary and variation of constants costs $\exp(2.36\log T+4)$. Including the norm change gives $|U|,|U'|<10^{25}$. Thus $|F|\le M_0=10^{30}$ and $|F-F_N|<\epsilon=10^{-101}$.

\paragraph{Existence, uniqueness and simplicity inside the box.} Take $F$ as two real components. The ball run encloses $|F_N(0)|<10^{-102}$ and the inverse infinity norm of its forward-difference matrix $\mathcal B$ at step $s=10^{-68}$ below 20. For $r=10^{-64}$, Cauchy bounds on coefficients give on the real square
\[
 \|DF-\mathcal B\|_\infty\le
 \frac{M_0}{d_0}\left[\frac{2}{(1-r/d_0)^3}-2\right]
 +\frac{2M_0s}{d_0^2(1-s/d_0)}+\frac{4\epsilon}{s}.
\]
The first term sums $j(j+1)$ derivative contributions at degree $j\ge2$, the others bound the two chords and their truncations. Thus $X-\mathcal B^{-1}F(X)$ has Lipschitz constant below $10^{-20}$ and centre displacement below $10^{-98}$. It maps the square strictly inside itself. Its unique fixed point is a simple real zero. This is a local result only.
The inequality $\norm{I-\mathcal B^{-1}DF}_\infty<1$ gives invertibility at the zero. No proof assistant was used.

\end{document}